\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\qq}{\mathfrak q}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}

\newcommand{\arx}[1]{arXiv~\texttt{#1}}
\newcommand{\aaa}{\mathfrak a}
\newcommand{\bb}{\mathfrak b}
\newcommand{\cc}{\mathfrak c}
\newcommand{\mm}{\mathfrak m}
\newcommand{\rr}{\mathfrak r}
\newcommand{\ff}{\mathfrak f}
\newcommand{\el}{\mathfrak l}
\newcommand{\A}{\mathbb A}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\N}{\mathrm N}
\newcommand{\cR}{\mathcal R}
\newcommand{\cH}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cG}{\mathcal G}
\newcommand{\cW}{\mathcal W}
\newcommand{\cB}{\mathcal B}
\newcommand{\cV}{\mathcal V}
\newcommand{\nm}{\operatorname{nrd}}
\newcommand{\E}{\mathbb E}
\newcommand{\sieve}{\Lambda_{\rm S}}
\newcommand{\tht}{\vartheta}
\newcommand{\ad}{\mathfrak d}
\newcommand{\OOx}{\OO^\times}
\author{Tianze Wang and Xiaodong Zhao}
\date{}
\title{Four squares of prime elements in number fields}
\begin{document}
\maketitle
\vspace{-2.7em}
\begin{abstract}
Let $n$ be a totally positive algebraic integer of absolute norm $X$ in a
fixed number field. Under the local unit conditions we obtain
$\gg X(\log X)^{-C}$ representations of $n$ by four prime squares of
distinct norms. We also prove a lower bound for the number of primes $p$
for which $n-p$ has many representations by two prime squares.
\end{abstract}

\makeatletter
\begingroup
\renewcommand{\@makefntext}[1]{\noindent#1}
\footnotetext{%
}
\endgroup
\makeatother

\section{Introduction}
Let $K$ be a fixed number field of degree $d$, with ring of integers $\OO$.
We call $x\in\OO$ a prime element if $(x)$ is a nonzero prime ideal.
Write $\N\aaa=[\OO:\aaa]$, $\N x=|N_{K/\Q}x|$, $q=\N\pp$ for a prime
ideal $\pp$, and $x_v$ for the image of $x$ at an infinite place.
Use the ordinary complex modulus. Throughout, $n\in\OO$ is nonzero and
positive at every real place, $X=\N n$ and $L=\log X$.

Over $\Q$, Ding, Li, Liu, Sun and Zhao \cite{Ding} gave lower bounds
for the number of representations of $n$ by four prime squares and
for the number of primes $p$ for which $n-p$ has many representations
by two prime squares. For earlier work on the second problem with
almost prime squares, see \cite{BGLM}. We extend both bounds to $K$,
where a prime ideal may have infinitely many generators. In the first
problem we control all conjugates and separate the four absolute norms.
In the second we count distinct unordered pairs of prime ideals.
All implied constants may depend on $K$. The assertions concern all
sufficiently large $X$.

\begin{theorem}\label{sq}
Suppose $n\equiv1\bmod\pp$ whenever $q=3$ and, for each $\pp\mid2$,
\begin{equation}\label{dy}
 n\equiv u_1^2+u_2^2+u_3^2+u_4^2\pmod{\pp^{2v_\pp(2)+1}},
 \qquad u_j\in\OO_\pp^\times .
\end{equation}
For some $C=C(K)>0$ there are $\gg X L^{-C}$ ordered representations
\[
 n=x_1^2+x_2^2+x_3^2+x_4^2,\qquad
 |x_{j,v}|\asymp |n_v|^{1/2}\quad(v\mid\infty),
\]
by prime elements whose absolute norms are pairwise distinct.
\end{theorem}

\begin{theorem}\label{mix}
Suppose $n\not\equiv0\bmod\pp$ for $q=2$ and
$n\not\equiv2\bmod\pp$ for $q=3$. Fix $B>0$, $0<\alpha<1/2$ and
$\eps>0$. There are $\gg X L^{-C}$ prime elements $p$, generating
distinct ideals, such that
\begin{equation}\label{win}
 \left|p_v/n_v-5/12\right|<1/24\quad(v\mid\infty),\qquad n-p=x^2+y^2 .
\end{equation}
For each such $p$ the representations give at least $L^B$ distinct
unordered pairs $\{(x),(y)\}$ of prime ideals. The three prime ideals
are pairwise distinct and $\min(\N x,\N y)>X^\alpha$. One may impose
\[
 \max(|x_v|,|y_v|)\ll |n_v|^{1/2}
 \begin{cases}1&i\notin K,\\ \exp(L^\eps)&i\in K.\end{cases}
\]
Here $i^2=-1$, and the constants and threshold may depend on the fixed parameters.
\end{theorem}

The congruence conditions in Theorems~\ref{sq} and~\ref{mix} are
precisely the finite local conditions for solutions in units.
For odd $q$ and $t\ne0$ the number of pairs of nonzero elements of
$\F_q$ with $a^2+b^2=t$ is
\[
 q-\chi_q(-1)-4\one_{t\in(\F_q^\times)^2},
\]
where $\chi_q$ is the quadratic character. Indeed the unrestricted count
is $q-\chi_q(-1)$ by the binary norm formula. For $q\ge7$ every nonzero
$t$ occurs and every element is a sum of two nonzero elements. For $q=5$
four signs suffice, while for $q=3$ four unit squares sum to $1$.
At odd primes the solutions lift by smoothness. At dyadic primes fix
three coordinates and apply Hensel's lemma to the fourth in \eqref{dy}.
For \eqref{win} it suffices that $a,b,n-a^2-b^2$ be nonzero in $\F_q$.
For odd $q>3$ choose a nonsquare different from $n$ for $a^2+b^2$.
For even $q>2$ vary $b$ with $a=1$. The two remaining fields give the
conditions of Theorem~\ref{mix}.

Over $\Q$ the respective tests are $n\equiv4\bmod24$ and
$n\equiv1,3\bmod6$. In $\Z[i]$ put $\pi=1+i$. The four units
$\pm1,\pm i$ represent the units modulo $\pi^3$, so the unit squares
modulo $\pi^5$ are $\pm1$. The two tests become
$n\equiv0,\pm2,\pm4\bmod\pi^5$ and $\pi\nmid n$. For instance,
\begin{align*}
80+16i&=(5+4i)^2+(6-5i)^2+(4+i)^2+(7+2i)^2,\\
(31+170i)-(11+70i)&=(3-2i)^2+(8+7i)^2\\
                 &=(5+4i)^2+(6+5i)^2 .
\end{align*}
In $K=\Q(\sqrt5)$ write $n=a+b\omega$, $\omega=(1+\sqrt5)/2$.
Both $2$ and $3$ are inert. The unit squares modulo $8$ have coefficient
pairs $(1,0),(1,1),(2,3),(2,7),(5,0),(5,5)$, by squaring modulo $8$
with the coefficients taken modulo $4$. Their fourfold sumset consists
of the $52$ classes satisfying
\[
 (a,b)\bmod4\notin\{(2,1),(3,0),(3,3)\}.
\]
There is no finite restriction in Theorem~\ref{mix} for this field.

Fixing two of the four squares leaves a binary equation, just as
fixing $p$ does in \eqref{win}. To vary the two remaining coordinates
without changing their sum of squares, we use the identity
\[
 (au-bv)^2+(bu+av)^2=h(u^2+v^2),\qquad h=a^2+b^2.
\]
Following \cite{Ding}, we fix $h$ and average over choices of $(a,b)$
such that any two distinct rotations give four pairwise independent
linear forms in $u,v$. Kai's $U^3$ estimate \cite{Kai} then bounds
the off-diagonal terms in the mean square error when we replace the
prime weight by its Siegel model (Lemma~\ref{transfer}).

For Theorem~\ref{sq} we apply this argument to both pairs. A spectral
estimate for quaternion norms counts primitive representations in
prescribed residue classes. This allows us to sieve the four coordinates
while keeping their absolute norms in disjoint intervals.

For Theorem~\ref{mix} we must first write $(n-p)/h=u^2+v^2$.
If $i\notin K$, a half-dimensional sieve \cite{FI,Iwaniec} and a
switch of variables exclude odd inert prime factors. Auxiliary split
primes remove the class group obstruction to an integral representation.
If $i\in K$, the norm factors as $(u+iv)(u-iv)$ and we select a divisor
of norm just below $X^{1/2}$. In both cases the resulting points form
a thin set. We bound the variance of the model average on a larger
sifted set of comparable size, leaving enough rotations to obtain
$L^B$ distinct pairs of ideals even after accounting for associates.

\section{Lattice estimates and the prime weight}
By the unit theorem we may replace $n$ by $e^2 n$, $e\in\OOx$, so that
$|n_v|\asymp X^{1/d}$ for all $v$. Multiplication by $e$ on the square
variables and by $e^2$ on the linear variable preserves the assertions,
including the local tests. Put $T=X^{1/(2d)}$.
Give $K_\infty=K\otimes_\Q\R$ the measure for which $\OO$ has covolume one.
In a box of sides $O(R)$ the count in a translate of $\aaa$ is
\begin{equation}\label{lat}
 \frac{\vol(\text{box})}{\N\aaa}+
 O\left((1+R/(\N\aaa)^{1/d})^{d-1}\right).
\end{equation}
Here and below the box coordinates are real coordinates in a fixed basis.
The shortest nonzero vector has length $\gg(\N\aaa)^{1/d}$ by the norm
inequality. Minkowski's second theorem gives a fundamental cell of diameter
$\ll(\N\aaa)^{1/d}$. Counting the cells meeting the boundary proves the
claim. For two copies, a box of sides $T X^{o(1)}$ cut by a bounded number
of hyperplanes has total boundary error over any selection of classes
modulo $\aaa$ at most
$X^{1-1/(2d)+o(1)}(\N\aaa)^{1/d}$ if $\N\aaa\le X^{1/4}$.
This follows by multiplying the boundary estimate in dimension $2d$
by $(\N\aaa)^2$.

Write $\tau$ for the ideal divisor function. For $Z=X^{1+o(1)}$,
$\N\bb=X^{o(1)}$, $(b,\bb)=1$ and fixed $j\ge1$ we shall use
\begin{equation}\label{div}
 \sum_{\substack{0\ne t\in\OO,\ |t_v|\ll Z^{1/d}\\t\equiv b\bmod\bb}}
 \tau((t))^j\ll (Z/\N\bb)L^{O_j(1)} .
\end{equation}
Take $Z'=C Z$ with $\N t\le Z'$. Remove the at most three prime factors,
with multiplicities, of norm exceeding $(Z')^{1/4}$. Group the remaining
factors successively, stopping each time the norm reaches $(Z')^{1/4}$.
There are at most five groups and each has norm at most $\sqrt{Z'}$.
By submultiplicativity the summand is bounded by a constant times the sum
of $\tau(\ad)^{5j}$ over divisors of norm at most $\sqrt{Z'}$. Apply
\eqref{lat} modulo $\bb\ad$ and use the Euler product bound
$\sum_{\N\ad\le Z'}\tau(\ad)^{5j}/\N\ad\ll L^{O_j(1)}$.

Put $Y=\lceil T\exp(L^b)\rceil$ with $b>0$ small, and
$z=\exp((\log Y)^{1/10})$. Let $\cW$ consist of the prime ideals of
residue characteristic less than $z$, and put
$P_0=\prod_{\pp\in\cW}(1-1/q)\asymp L^{-1/10}$ and
$\kappa_K=\Res_{s=1}\zeta_K(s)$. For $x\ne0$ write
\[
 \tht(x)=\one_{(x)\ {\rm prime}}\log\N x,\qquad
 \sieve(x)=\frac{\one_{\pp\nmid(x)\ (\pp\in\cW)}}{\kappa_K P_0}
       \{1-\chi((x))(\N x)^{\beta-1}\}.
\]
Both weights vanish at zero. The term containing $\chi$ is present only
if there is an exceptional real zero $\beta$ in the sense of
\cite[Definition 6.2]{Kai}. Its quadratic Hecke character has finite
conductor $\ff$ with $\N\ff<z$. On principal ideals it depends on the
residues and real signs. A prime factor $\el$ of $\ff$ of largest norm
has $\N\el\to\infty$ along the exceptional sequence. Indeed the odd part
is squarefree, the dyadic exponents are bounded and no fixed character
can have zeros tending to one. The component at $\el$ is the nontrivial
quadratic character. Otherwise set $\ff=(1)$ and omit all conditions
at $\el$.

Fix a norm-length compatible integral basis as in \cite{Kai} and extend the weights on $[-Y,Y]^d$ by zero
to $D=\OO/P\OO$, for a rational prime $20Y<P<40Y$. By
\cite[Theorem 9.1]{Kai}, for some $\kappa>0$,
\begin{equation}\label{u3}
 \|\tht-\sieve\|_{U^3(D)}\ll \exp(-L^\kappa),\qquad
 \|\tht\|_\infty+\|\sieve\|_\infty\ll L .
\end{equation}
Here the cube averages use probability measure. The supported cubes
lift to the basis box, so that changing from the box normalization costs
a bounded factor. To discard higher prime powers use
$\|f\|_{U^3}\le\|f\|_2$. There are $O(Y^{d/2}L^{O(1)})$ such elements
by the ideal count and the logarithmic unit lattice.

We use the fundamental lemma of the sieve \cite[Lemma 6.3]{IK} for
squarefree ideals. One can order prime ideals by norm and label them by
successive rational primes. By the prime ideal theorem the label equals
$q(1+O_A((\log q)^{-A}))$ for each fixed $A$. Products of distinct labels
of size at most $X$ differ from the corresponding ideal norms by at most
$X^{o(1)}$ in either direction, on separating finitely many small primes.
Unused labels have density zero. This also permits sieving only a subset
of primes below a given bound.

\section{A mean square over rotations}\label{rot}
Let $E=K[I]$, $I^2=-1$, with involution $I\mapsto-I$, and put
$\cR=\OO[I]$, $Q(w)=w\bar w$. Thus $Q(a+Ib)=a^2+b^2$.
If $i\in K$ we use the coordinates $(u,v)=(a+ib,a-ib)$, so $Q=uv$
and $\cR=\{(u,v)\in\OO^2:u\equiv v\bmod 2\OO\}$.
In either case $\cR$ is maximal at odd primes.

Take a fixed, sufficiently deep dyadic ray modulus so that the
multipliers below belong to $\cR$ and are $1$ modulo $2\cR$ at dyadic
places. In the field case choose degree-one principal prime ideals of
$E$ in the identity ray class above odd split $\pp$. Retain just one
above each $\pp$ and take a ray generator $\pi_\pp$ with conjugates of
size $\asymp q^{1/(2d)}$. In the split case take degree-one prime ideals
in the identity ray class of $K$ with balanced generator $\rho_\pp$ and
put $\pi_\pp=(\rho_\pp,1)$. In both cases $(Q(\pi_\pp))=\pp$.

Choose $0<5\nu<b<\min(\kappa/4,1/20)$, with $2b<\eps$ for
Theorem~\ref{mix}. Set
\[
 U=\exp(L^{\nu/2}),\quad V=\exp(L^\nu),\quad k=\lceil A_0\log L\rceil .
\]
Let $\cH$ and $\cJ$ consist of products of $k$ distinct primes just
chosen, coprime to $(n)\ff$, of norms respectively in $(U,V]$ and
$(L^{10},U]$. For $H\in\cH,J\in\cJ$ put $H_0=\N H,J_0=\N J$.
By partial summation the prime ideal theorem in fixed ray classes
gives a sum of reciprocal norms
$\asymp\log L$ in either interval, with loss $\ll L^{-9}$ from the
excluded primes. If this sum is $S$, the reciprocal sum over products
is at least $(S-k L^{-10})^k/k!$. Thus
\begin{equation}\label{mass}
 H_0J_0\le \exp(L^{2\nu}),\qquad
 W_{\cH}=\sum_{H\in\cH}H_0^{-1}\gg L^{-C},\quad W_{\cJ}\gg L^{-C}.
\end{equation}
Here $A_0$ is a large fixed constant and $C$ may depend on $A_0$.

Choose either $\pi_\pp$ or $\bar\pi_\pp$ at each factor of $H$.
Multiply all products by the same ray unit of $K$ so that their common
norm $h$ satisfies $|h_v|\asymp H_0^{1/d}$. This is possible since
$Q(e)=e^2$ for $e\in K$. In the field case multiply each product by a
relative unit of norm one in the ray subgroup to make every infinite
absolute value $\asymp H_0^{1/(2d)}$. The relative unit lattice has full
rank in the kernel of the logarithmic norm map by the unit theorem.
Use fixed fundamental parallelepipeds throughout. In the split case
the logarithms of both components are $O(L^{2\nu})$ in absolute value.
The resulting set $\Gamma_H$ has $G=2^k$ elements, distinguished by
their valuations above the split primes. Use $j,\Gamma_J$ similarly.

For $\cG\subset\Gamma_H$, $g=\#\cG>0$, define
\[
 A_\gamma(w)+IB_\gamma(w)=\gamma w,\qquad
 T_H(f;w)=g^{-1}\sum_{\gamma\in\cG}f(A_\gamma(w))f(B_\gamma(w)).
\]
Write $\Delta_H=T_H(\tht;\cdot)-T_H(\sieve;\cdot)$.
\begin{lemma}\label{transfer}
Let $J\in\cJ$ or $J=(1)$. In a bounded union of parallelepipeds in
$\cR\otimes\R$ suppose the coordinates of $w$ and all the forms lie in
the basis box of \eqref{u3}. If there are $O(M)$ lattice points with
$hQ(w)\equiv n\bmod J$, where $M=X/(H_0J_0)$, then on these points
\[
 \sum_w|\Delta_H(w)|^2\ll_D M(L^4/g+L^{-D})
\]
for any fixed $D>0$.
\end{lemma}
\begin{proof}
The diagonal costs $O(ML^4/g)$. For $\gamma\ne\gamma'$ the determinants
of pairs of the four forms are, up to sign, $h$ and the two coordinates
of $\gamma\bar\gamma'$. If either coordinate vanished then
$\gamma/\gamma'\in\{\pm1,\pm I\}$, contrary to the valuations.
Their absolute norms are $\le\exp(O(L^{2\nu}))<P$. Each pair thus gives
an automorphism of $(\OO/P\OO)^2$.

Approximate the region from within by basis boxes of side
$T\exp(-L^{2b})$. The boundary costs $O(X\exp(-L^{2b}/2))$ points,
and there are $\exp(O(L^{2b}))$ boxes. Expand the congruence on the
lattice by additive characters modulo $J$, with sum of absolute
coefficients at most $J_0^2$. Restricted to a box, each such phase on
$(\OO/P\OO)^2$ has Fourier coefficients of total absolute value
$\ll(\log P)^{2d}$ by geometric summation. Telescope the differences
in each off-diagonal term. Keep one factor $\tht-\sieve$ and absorb
the frequency into two of the other forms. Three applications of
Cauchy's inequality along the kernels of the other three forms give
the generalized von Neumann bound $O(L^3\|\tht-\sieve\|_{U^3})$ for
the normalized average. Each kernel maps bijectively onto the target
group under the retained form. Multiplication by $P^{2d}$ and the
preceding losses is admissible by \eqref{u3} and $2b<\kappa$.
\end{proof}

\section{Primitive representations by four squares}
Put $F(x)=\sum_{i=1}^4 x_i^2$. Require the four coordinates to be units
at every dyadic prime and primitive as a vector at every odd prime.
Choose $s_v^2=n_v$, with $s_v>0$ at the real places. Fix a positive
real unit vector $a$ with distinct entries.

\begin{lemma}\label{quaternion}
There is a bounded nonnegative weight $\omega(x/s)$ supported in an
arbitrarily small fixed neighbourhood of $a$ at every infinite place
such that the weighted number $R_0$ of the preceding representations
of $n$ is $\gg X$. For an odd squarefree ideal $\mm$ and a set of residue
classes $\mathcal C$ modulo $\mm$, the corresponding count is
\begin{equation}\label{eqd}
 R(\mathcal C)=R_0\mu_\mm(\mathcal C)
       \{1+O((\N\mm)^{C_1}X^{-c_1})\},\qquad c_1>0 .
\end{equation}
Here $\mu_\mm$ is the product of uniform probabilities on
$\{x\in\F_q^4\setminus\{0\}:F(x)=n\}$ for $\pp\mid\mm$.
\end{lemma}
\begin{proof}
The reduced norm on the quaternion algebra $D_K=(-1,-1)_K$ is $F$.
Choose a maximal order containing the standard order. At odd finite
places the latter is maximal and the algebra is split. Write
$G^1=\{g\in D_K^\times(\A_K):|\nm g|_\A=1\}$ and
$[G^1]=D_K^\times(K)\backslash G^1$.
Give the product $K_f$ of local maximal order unit groups volume one.
On each infinite fibre use Haar measure on $G_\infty^1$, translated by
a positive central scalar. The quotient has finite volume.

Take $U_f$ equal to $K_f$ away from $2\mm$, of principal level one at
$\pp\mid\mm$ and of sufficiently deep fixed principal level above $2$.
Periodize $\phi(x_\infty)\one_{U_f}(x_f)/\vol U_f$ on the left to obtain
$\Phi$. Here $\phi$ is nonnegative, smooth, of integral one and supported
near the identity of $G_\infty^1$. The distinct translates of its
adelic support are disjoint for a sufficiently small neighbourhood, by
discreteness with finite component in $K_f$. Thus
$\int\Phi=1$ and $\|\Phi\|_2^2\ll[K_f:U_f]\ll(\N\mm)^4$.

Let $b_\infty=sa$ and choose any local $b_v$ at the finite places
satisfying the conditions and $\nm b_v=n$. The dyadic choices exist
by \eqref{dy}. Then $b\in G^1$. All automorphic characters factor
through the reduced norm, by local abelianization after extension
along the positive split centre. By the Hasse--Schilling--Maass theorem
$n$ is a rational reduced norm, since it is positive at the ramified
real places. Every such character is therefore one at $b$. If $P_{\rm ch}$
is the projection onto these characters, we claim
\begin{equation}\label{spec}
 \langle R(b)\Phi,\Phi\rangle=C_U+O((\N\mm)^{C_1}X^{-c_1}),
 \quad C_U=\|P_{\rm ch}\Phi\|_2^2\ge\vol([G^1])^{-1}.
\end{equation}

Indeed, extend the representation trivially along the positive split
centre. On the non-character discrete spectrum use Jacquet--Langlands
\cite{JL} and the bound towards Ramanujan of Blomer and Brumley
\cite{BB}. The continuous spectrum in the split case is tempered at
the finite places. At a split finite place let $m_v$ be the difference
of the two elementary divisor valuations, in decreasing order.
The matrix coefficient bound \cite[Section 2.5.1, (2.8)]{MV} on the $U_v$-fixed
vectors gives, for the compressed translation, an operator norm
\[
 \ll [K_v:U_v]^{C'}\{(1+m_v)q_v^{-m_v/2}\}^{1-2\theta},
 \qquad \theta=1/5.
\]
Here $K_v$ denotes the local maximal compact subgroup in this formula.
In fact the spherical function at distance $m$ is
$q^{-m/2}(1+m(q-1)/(q+1))$. At level zero the Sobolev factor of a
unit vector is one. At positive level $l$ it is bounded by a fixed
power of $q^l$, hence by a fixed power of the index. Use
unitarity when $m_v=0$, at infinity and at division places. Multiply
the bounds in each restricted tensor product and take the uniform
bound in the spectral decomposition. At odd primes $m_v=v_\pp(n)$.
At split dyadic primes the matrix content is bounded since the standard
order contains a fixed ideal multiple of the maximal order. At division
places the compact set with unit coordinates avoids norm zero, so that
$v_\pp(n)$ is bounded. Hence $\prod_{\rm split}q_v^{m_v}\asymp X$.
The divisor bound and the estimate for $\|\Phi\|_2^2$ prove \eqref{spec}.

Unfold the inner product. The summation variable $\beta\in D_K^\times(K)$
has $\nm\beta/n$ a unit close to $1$ at every infinite place, hence
equal to $1$. The finite integral equals
\[
 \frac{\vol\{u\in U_f:\beta_f^{-1}ub_f\in U_f\}}{(\vol U_f)^2}
 =\frac{\one_{\beta_f\in U_fb_fU_f}}{\vol(U_fb_fU_f)} .
\]
The infinite integral is $\omega(\beta/s)$, where
$\omega(y)=\int\phi(x)\phi(y^{-1}xa)\dd x$. This proves the required
support assertion. Each double coset meeting the exact norm condition
therefore contributes its volume times the right side of \eqref{spec}.

At odd places every nonzero residue matrix of determinant $n\bmod\pp$
lifts with determinant exactly $n$ by smoothness. The primitive lifts
of determinant $n$ form one orbit under left and right multiplication
by $\mathrm{SL}_2(\OO_v)$, by elementary divisors and adjustment by
diagonal units. These actions normalize the level subgroup. Thus the
total volume of double cosets meeting each class is the same. The
dyadic conditions are unions of double cosets on the norm fibre at
the chosen level, which may also record any fixed refinement of the
dyadic classes. Comparing with the unrestricted count at the same level
gives \eqref{eqd} when the error is small. For larger levels use
$\mu_\mm(\mathcal C)\ge(\N\mm)^{-4}$ for nonempty support and enlarge
$C_1$.

At level $\mm=(1)$ the primitive odd double coset has volume
$q^a(1+q^{-1})$ for $a=v_\pp(n)>0$, and one otherwise, by the index
formula for sublattices with cyclic quotient. At split dyadic places
even a single allowed double coset has volume $\gg q^{v_\pp(n)}$,
since passage to fixed level loses at most the square of the index.
Division places contribute a bounded positive factor. This gives
$R_0\gg X$.
\end{proof}

\section{Proof of Theorem~\ref{sq}}
Fix $H,J$ and $\gamma\in\Gamma_H,\delta\in\Gamma_J$. Impose
\begin{equation}\label{lines}
 x_1+Ix_2\in\gamma\cR,\qquad x_3+Ix_4\in\delta\cR.
\end{equation}
The determinants generate $H,J$, respectively. Since these are odd
and squarefree, the conditions specify one isotropic line in the
appropriate pair of coordinates at each prime dividing $HJ$.

The primitive local counts for $F=n$ are $q^3-q$ if $\pp\nmid n$ and
$q^3+q^2-q-1$ otherwise, by counting matrices of given determinant.
Setting one coordinate to zero leaves $q^2+O(q)$ choices, and setting
two to zero leaves $O(q)$, by the binary count. The probability of
four units is consequently $u_\pp=1-4/q+O(q^{-2})$, positive by
the local tests. At $\pp\mid HJ$ the specified line has $q-1$ nonzero
points and the other pair has $q+O(1)$ choices with unit coordinates.
The joint probability is $q^{-1}(1+O(q^{-1}))$.

If an exceptional character occurs, impose $\chi((x_i))=-1$ for all
$i$. The real signs are fixed on the support. Condition on admissible
unit classes at the other primes of $\ff$, refining the dyadic level
by a fixed amount. At $\el$ the four required quadratic signs have
representatives $b_i$, and the corresponding count is
\[
 2^{-4}\#\{y\in(\F_q^\times)^4:\textstyle\sum b_i^2y_i^4=n\}
 =q^3/16+O(q^2)
\]
by additive orthogonality and the Weil bound, even if $\el\mid n$.
Summing back over the conditioned classes costs only a constant factor.

Prescribe these conditions at $HJ$, $\ff$ and the fixed small primes.
Sieve the remaining primes in $\cW$ with densities $1-u_\pp$.
In \eqref{eqd} the prescribed odd modulus has norm $X^{o(1)}$.
Taking the level $X^{c_2}$ with $c_2>0$ sufficiently small makes the
sum of the remainders $O(R_0 X^{-c_1/2})$. Since $q<z^d=X^{o(1)}$
on $\cW$, the fundamental lemma gives a lower bound
$\gg R_0 P_0^4/(H_0J_0)$. Here $\sum_{\pp\mid HJ}1/q=o(1)$.
Each of the four weights is $\gg P_0^{-1}$ on this set. Thus
\begin{equation}\label{model}
 \sum_{\substack{F(x)=n\\\text{\rm\eqref{lines}}}}
 \omega(x/s)\prod_{i=1}^4\sieve(x_i)\gg M,\qquad M=X/(H_0J_0).
\end{equation}

In the field case all inverse images in \eqref{model} have size
$\ll T/H_0^{1/(2d)}$ for the first pair. In the split case group the
$\gamma$ by the integer parts of $\log|\gamma_{1,v}|$ at all places.
There are $L^{O_K(1)}$ groups. Within a group both component moduli
are comparable place by place, since $\gamma_1\gamma_2=h$. In either
case subdivide into a bounded number of sets so that the ratios to a
representative $\gamma^*$ are arbitrarily close to one at all embeddings.
Retain a largest set $\cG$ of size $\gg G L^{-O_K(1)}$. In the split
case take boxes $|w_{r,v}|\ll T/|\gamma^*_{r,v}|$ for $r=1,2$, with
enclosing squares at complex places. In both cases the volume is
$\asymp X/H_0$ and all images have size $O(T)$. Proceed similarly for $J$.

Let $\cV$ consist of pairs in these boxes with $hQ(w)+jQ(w')=n$ for
which the image under the representative pair, divided by $s$, lies
in a slightly enlarged neighbourhood of $a$. Choose the support in
Lemma~\ref{quaternion} small first, and then the ratios close enough
to one. All inverse images in \eqref{model} lie in $\cV$, and for
every retained rotation the four absolute norms lie in disjoint
intervals about $a_i^d X^{1/2}$. Both partial sums have modulus
$\asymp X^{1/d}$ at each place. Averaging \eqref{model} gives
\[
 \sum_{\cV}T_H(\sieve;w)T_J(\sieve;w')\gg M .
\]
On the first box $hQ(w)\equiv n\bmod J$ allows
$\prod_{\pp\mid J}(q-1)\le J_0$ classes, so \eqref{lat} gives $O(M)$
points. We apply Lemma~\ref{transfer} on the full box with this
congruence, before restricting the pairs.

For $t\ne0$ let $r_H(t)$ count the points in the box with $Q(w)=t$.
Then $r_H(t)\ll L^{O_K(1)}\tau((t))$. In the field case first count
ideals of relative norm $(t)$ in the maximal order and then generators.
In the split case choose the ideal of the first component and a generator.
In either case the bounds on conjugates and the logarithmic unit lattice
give the asserted logarithmic factor. If $m(w)$ counts the admissible
partners, then
\begin{align*}
 \sum_w m(w)^2&\le\sum_{ht+jt'=n}r_H(t)r_J(t')^2\\
 &\le\left(\sum_{ht\equiv n\bmod J}r_H(t)^2
           \sum_{jt'\equiv n\bmod H}r_J(t')^4\right)^{1/2}
 \ll ML^{C_3}
\end{align*}
by \eqref{div}, with zero arguments excluded. The constant $C_3$ is
independent of $A_0$. Cauchy's inequality, Lemma~\ref{transfer} and
$T_J\ll L^2$ permit replacement of both model averages by the prime
averages at a total cost $o(M)$ for large $A_0,D$.

For some fixed pair of rotations there are therefore $\gg M/L^4$
distinct representations. For a given representation put
$t=x_1^2+x_2^2$. Its multiplicity on summing over $H,J$ is at most
$\tau((t))\tau((n-t))$, since $H\mid(t)$ and $J\mid(n-t)$.
The sum of the squares of these bounds over all such representations
is $\ll X L^{O_K(1)}$ by the same binary count with $H=J=(1)$ and
\eqref{div}, followed by Cauchy's inequality in $t$. Another application
of Cauchy's inequality and \eqref{mass} proves Theorem~\ref{sq}.

\section{Prime elements in arithmetic progressions}\label{bv}
For $0\le\Psi\le1$ smooth in a fixed compact subset of $K_\infty^\times$
with uniformly bounded derivatives put $\Psi_X(x)=\Psi(x/X^{1/d})$,
$I_X=X\int\Psi/\kappa_K$ and $\varphi(\qq)=\#(\OO/\qq)^\times$.
\begin{lemma}\label{BV}
For each $A,j>0$ there exists $D=D(A,j,K)$ such that
\[
 \sum_{\N\qq\le X^{1/2}L^{-D}}\tau(\qq)^j E(\qq)\ll_A XL^{-A},
 \quad E(\qq)=\max_{(a,\qq)=1}
 \left|\sum_{x\equiv a\bmod\qq}\tht(x)\Psi_X(x)
                   -\frac{I_X}{\varphi(\qq)}\right|.
\]
\end{lemma}
\begin{proof}
By \eqref{lat}, $E(\qq)\ll X L^{O(1)}/\N\qq$ in this range.
Cauchy's inequality and the divisor sum bound reduce the assertion
to $j=0$. Replace $\tht(x)$ by the ideal von Mangoldt weight
$\Lambda((x))$. Higher powers contribute $\ll X^{1/2}L^{O(1)}$ per
modulus. Expand in multiplicative characters of the residue ring,
extended by zero. Passing to primitive characters costs only powers of
$L$ per modulus from powers of primes dividing $\qq$. For the principal
term apply Mitsui's prime number theorem \cite{Kai,Mitsui}.
Since $\varphi(\qq\bb)\ge\varphi(\qq)\varphi(\bb)$ and
$\sum_{\N\bb\le X}1/\varphi(\bb)\ll L^{O(1)}$, it remains to save any
power of $L$ over $X$ in
\[
 \sum_{1<\N\qq\le X^{1/2}L^{-D}}\frac1{\varphi(\qq)}
  \sum_{\chi\bmod\qq}^{*}
  \left|\sum_{x\ne0}\Lambda((x))\chi(x)\Psi_X(x)\right|.
\]
For $\N\qq\le L^R$ this follows by summing Mitsui's formula in reduced
classes with the Siegel bound, and partial summation. Here $R$ is fixed.
The residue characters need not be trivial on global units.

For a fixed fractional ideal $\aaa$ choose an isomorphism of
$\OO/\qq$-modules $\aaa/\qq\aaa\simeq\OO/\qq$ and denote the induced
function by $\chi_\aaa$. For coefficients in a box of side $O(M^{1/d})$
we have
\begin{equation}\label{large}
 \sum_{\N\qq\le Q}\frac{\N\qq}{\varphi(\qq)}
 \sum_{\chi\bmod\qq}^{*}\left|\sum_{u\in\aaa}a_u\chi_\aaa(u)\right|^2
 \ll_\aaa(M+Q^2)\sum|a_u|^2 .
\end{equation}
Expand by primitive Gauss sums of modulus $(\N\qq)^{1/2}$ and apply
character orthogonality. The resulting distinct additive frequencies
are separated modulo the trace dual $\aaa^\vee$ by $\gg Q^{-2/d}$,
since their differences belong to $(\qq_1\qq_2)^{-1}\aaa^\vee$.
The additive large sieve gives \eqref{large}. Equivalently, in the dual
inequality majorize the box by a product of scaled squared sinc functions
of width $C(M^{1/d}+Q^{2/d})$. Poisson summation leaves only the diagonal
by the support of the Fourier transform.

Split the ideal convolutions at $X^{1/10}$ using
\[
 \Lambda=\Lambda_{\le}+\mu_{\le}*\log-\mu_{\le}*\Lambda_{\le}*1
             +(\mu_>*1)*\Lambda_>.
\]
The first term vanishes on the support. In the next two terms an ideal
$\ad$ of norm at most $X^{1/5}$ divides $(x)$. If $(\ad,\qq)\ne1$
the sum vanishes. Otherwise split the lattice $\ad$ modulo $\qq\ad$.
The zero frequency cancels for a nonprincipal character and the other
frequencies are $\gg(\N(\qq\ad))^{-1/d}$ in length. As
$\N(\qq\ad)\le X^{7/10}$, smooth Poisson summation saves arbitrary powers
of $X$, also with the factor $\log(\N x/\N\ad)$.

In the last term write $\bb\cc=(x)$ with norms of orders $M,N$,
$MN\asymp X$, $M,N\gg X^{1/10}$. For a fixed ideal class representative
$\aaa$ write $\bb=u\aaa$, $\cc=v\aaa^{-1}$. Choose one balanced $u$
for each $\bb$, independently of the character. Then $v=x/u$ is unique
and balanced. Allowing all these $v$ retains all associates of $x$.
Use dual module generators so that
$\chi(uv)=\chi_{\aaa^{-1}}(u)\chi_\aaa(v)$. On the two rescaled boxes
a smooth Fourier expansion separates $\Psi_X(uv)$ with bounded sum of
absolute coefficients. The squared coefficient sums are
$\ll M L^{O(1)}$ and $\ll N L^{O(1)}$, since each ideal has boundedly
many balanced generators. For $\N\qq\asymp Q$ Cauchy's inequality and
\eqref{large} now give
\[
 \ll L^{O(1)}\frac{\sqrt{MN(M+Q^2)(N+Q^2)}}Q
 \ll L^{O(1)}(X/Q+X^{19/20}+X^{1/2}Q).
\]
Summing the dyadic ranges and taking $R,D$ large proves the lemma.
\end{proof}

\section{Shifted primes and integral norms}\label{shift}
Choose $\Psi_X$ supported in the window in \eqref{win} by pulling back
a fixed smooth weight in the variables $p_v/n_v$. Then $I_X\asymp X$.
Write $t=(n-p)/h$. On this support $|t_v|\asymp(X/H_0)^{1/d}$ and
$t$ is positive at the real places.

At each dyadic place choose units $a_v,b_v$ such that
$t_v^*=a_v^2+b_v^2\ne0$ and $n-t_v^*$ is a unit. This is possible
by the local test and a small perturbation, with finitely many choices
as $n$ varies. Fix a sufficiently deep dyadic modulus $\mm_2$.
If $t\equiv t_v^*\bmod\mm_2$ locally then
$(a_v+Ib_v)\sqrt{t/t_v^*}$ is an integral preimage with unit coordinates.
Write $\cc_2=\prod_{\pp\mid2}\pp^{v_\pp(t_v^*)}$ and take $\cc_2\mid\mm_2$.

\begin{lemma}\label{norm}
Suppose $E$ is a field. There is a squarefree product $\cc$ of boundedly
many odd split primes of norms in $[L^4,L^5]$, coprime to $(n)\ff$,
with the following property. Suppose $t$ is balanced, positive at the
real places, satisfies the preceding dyadic congruences and
$(t)=\cc_2\cc\bb$, where $\bb$ is supported on odd split primes
coprime to $\cc$. Then $t=Q(w)$ with $w\in\cR$ having unit coordinates
at dyadic places and $|w_{v'}|\ll(\N t)^{1/(2d)}$ at all infinite
places of $E$.
\end{lemma}
\begin{proof}
Let $S$ be the norm-one torus of $E/K$. Take its integral unit subgroup
$U_v^1$ at odd places and a sufficiently small open subgroup at dyadic
places preserving the specified local conditions. The quotient
\[
 S(\A_{K,f})/(S(K)\textstyle\prod U_v^1)
\]
is a quotient of a fixed dyadic ray class group of $E$. Indeed
$z\mapsto z/\bar z$ is surjective locally by Hilbert 90 and admits unit
lifts almost everywhere. Principal ideles and sufficiently deep ray
units map into the denominator. For every nonidentity class choose a
degree-one prime $\mathfrak P$ in a ray class above it with distinct
underlying primes in the stated interval. The fixed ray class prime
ideal theorem allows the exclusions, since $(n)\ff$ has $O(L)$ prime
factors. Take $\cc$ to be the product of the underlying primes.

The element $t$ is everywhere a local norm, hence a global norm $Q(w_0)$
by the cyclic Hasse norm theorem. Choose integral local preimages $w_f$,
initially assigning valuation one to $\bar{\mathfrak P}$ above each
factor of $\cc$. Moving this valuation to $\mathfrak P$ multiplies
the class of $w_f/w_0$ by the corresponding chosen class. At most
one change is needed to make it trivial. Writing $w_f/w_0=su$ with
$s\in S(K)$ and $u\in\prod U_v^1$ gives the desired integral element
$w_0s$. Balance it by relative ray units as in Section~\ref{rot}.
\end{proof}

Set
\[
 \mm=\mm_2\prod_{\substack{\pp\nmid2,\ q\le\log L\\\pp\ne\el}}\pp ,
 \qquad \N\mm=L^{O_K(1)} .
\]
For each $H$ choose $t_0\bmod\mm$ with the prescribed dyadic values,
and at each odd factor require $ht_0$ to be a nonsquare unit different
from $n$. At $q=3$ this uses the hypothesis. Then $n-ht_0$ is a unit
modulo $\mm$, since $h\equiv1$ at the dyadic residue fields.
At the odd factors every rotated pair of norm $ht_0$ has unit coordinates.

Put $\mathfrak Q=H\cc\mm$ and take the reduced class
\begin{equation}\label{ap}
 p\equiv n\bmod H\cc,\qquad p\equiv n-ht_0\bmod\mm .
\end{equation}
For $\pp\nmid\mathfrak Q$ the density for $\pp\mid\mathfrak t=(t)/(\cc_2\cc)$
is $g(\pp)=\one_{\pp\nmid n}/(q-1)$. Use $-$ for inert and $+$ for
split primes and write
\[
 V_\pm(y)=\prod_{\substack{\pp\nmid\mathfrak Q,\ q<y\\\pp\ {\rm of\ type}\ \pm}}
 (1-g(\pp)),\quad z_-=X^{1/2-\eta},\quad z_+=X^\delta,\quad
 Y_H=\frac{X V_-(z_-)V_+(z_+)}{L\varphi(\mathfrak Q)} .
\]
Here $0<\delta\ll\eta$ will be small constants. For both signs the
prime ideal theorem for the fixed quadratic extension gives
\begin{equation}\label{half}
 \prod_{\substack{u\le q<v\\\text{same type}}}(1-g(\pp))^{-1}
 \le(\log v/\log u)^{1/2}(1+O_K(1/\log u)).
\end{equation}
The product omits primes of $\mathfrak Q$. Uniformly $Y_H\asymp Y_*/H_0$
where $Y_*$ is obtained by omitting $H$ in the definition, and
$Y_*\gg X L^{-C_4}$ with $C_4$ independent of $A_0$.

\begin{proposition}\label{seed}
In total over $H$ there are $\gg\sum_HY_H$ primes in the window
satisfying \eqref{ap} for which $(\mathfrak t,H\cc)=1$ and
$\mathfrak t$ is supported on split primes of norm at least $z_+$.
\end{proposition}
\begin{proof}
Use weight $\tht(p)\Psi_X(p)/L$. For squarefree $\ad$ prime to
$\mathfrak Q$ of norm below $X^{1/2}$ the condition $\ad\mid\mathfrak t$
gives main term $I_X g(\ad)/(L\varphi(\mathfrak Q))$ and error
$O(E(\mathfrak Q\ad)/L)$, extending $g$ multiplicatively.
If $(\ad,(n))\ne1$ the count is zero since $\N p\asymp X$.
Lemma~\ref{BV} sums the errors over $H$ and
$\N\ad\le X^{1/2-\eta/7}$ with arbitrary logarithmic saving. The
multiplicity of a modulus is bounded by its divisor function.

For inert primes use the half-dimensional sieve
\cite[Appendix B, (B.1)--(B.2)]{FI} at level $D_-=X^{1/2-\eta/2}$.
For split primes use the fundamental lemma at $D_+=X^{\eta/3}$.
In applying the former one can pair inert primes, in order of norm,
with successive rational primes $3\bmod4$ since both counting functions
have main term $\frac12\operatorname{Li}$. The label estimate of
Section~2 applies with the same proof and preserves \eqref{half}.
For $s_\pm=\log D_\pm/\log z_\pm$ the inert upper and lower main terms
divided by $V_-$ are at most $2+o(1)$ and at least
$\tfrac12\sqrt{s_--1}-o(1)$, respectively. Both split terms divided
by $V_+$ are $1+O(\exp(-c s_+))$.
If $U_\pm,L_\pm$ majorize and minorize the sifted indicators $I_\pm$,
then
\[
 I_-I_+\ge L_-U_+-U_-(U_+-L_+).
\]
The combined level is $X^{1/2-\eta/6+o(1)}$.
For fixed $\eta$ take $\delta$ sufficiently small. The lower bound
is $\gg\sqrt\eta\sum_HY_H$. Requiring $(\mathfrak t,H\cc)=1$
costs $o(\sum_HY_H)$ by Lemma~\ref{BV} with the modulus
multiplied by one such prime, since
$\sum_{\pp\mid H\cc}q^{-1}\ll L^{-4}+k/U$ and $V_-V_+\gg L^{-1}$.

The product formula for the quadratic norm character shows that the
total multiplicity of the inert factors is even, by the real and
dyadic conditions on $t$. As $z_-^3\gg X$, a remaining exception has
$\mathfrak t=\bb\rr\mathfrak s$ with two inert primes, possibly equal,
of norms $z_-\le R=\N\rr\le\N\mathfrak s$. The split part has
$B_0=\N\bb\ll X^{2\eta}$, with all prime norms at least $z_+$.
Here $(\bb\rr,(n))=1$, since a common prime would divide $(p)$
and have smaller norm.

\subsubsection*{The upper bound after switching variables}
Fix $\tau_0=1/(1000d)$, $3\eta<\tau_0$, $Y_0=X^{\tau_0}$ and
$\aaa=\cc_2\cc\bb\rr$. Count $t\in\aaa$ of size
$O((X/H_0)^{1/d})$ in the given class modulo $\mm$ for which
$(t)/\aaa$ and $(n-ht)$ are prime. The underlying coset has lattice
$\mm\cc\bb\rr$. For $\pp\nmid\mm$, divisibility of $(t)/\aaa$ removes
one class in $\aaa/\pp\aaa$. If $\pp\nmid H\aaa$, divisibility of
$n-ht$ removes one more unless $\pp\mid n$. At factors of $H\aaa$
outside $\mm$ the latter element is already a unit. Sieving to $Y_0$
at level $X^{10\tau_0}$ gives the upper bound
\begin{equation}\label{switch}
 \ll Z\prod_{\substack{q<Y_0\\\pp\nmid\mm}}(1-1/q)
 V_-(Y_0)V_+(Y_0)\prod_{\pp\mid\bb}(1-g(\pp))^{-1}
 +O(Z X^{-c_K}),\qquad
 Z=\frac{X}{H_0\N\mm\,\N\cc\,B_0 R}.
\end{equation}
Indeed $Z\ge X^{1/2-2\eta-o(1)}$, and \eqref{lat} bounds the total
remainder by $X^{10\tau_0+o(1)}(Z^{1-1/d}+1)$ since there are at most
$2^{\omega(\ad)}$ classes at a sieve modulus $\ad$.

Sum over $\bb$ by completing the Euler product up to $X^{3\eta}$.
At each eligible split prime,
$1+1/((q-1)(1-g(\pp)))=(1-g(\pp))^{-1}$.
This cancels the split factors from $z_+$ to $X^{3\eta}$.
The split product from $X^{3\eta}$ to $Y_0$ is $\ll_{\tau_0}\sqrt\eta$
by the prime ideal theorem, since prime divisors of $n$ there have
reciprocal sum $o(1)$. Also $V_-(Y_0)\ll_{\tau_0}V_-(z_-)$,
$\sum_{z_-\le\N\rr\ll\sqrt X}1/\N\rr\ll\eta$, and the first product
in \eqref{switch} is $\ll\N\mm/(\varphi(\mm)L)$.
Thus the exceptions contribute $\ll_{K,\tau_0}\eta^{3/2}\sum_HY_H$
up to a negligible error. The constant is independent of $\delta$.
Choose $\eta$ small and then $\delta$ small to finish the proof.
\end{proof}

For each prime counted choose one $w$ from Lemma~\ref{norm}. These
primes determine $H$ uniquely by the factors of $(n-p)$ in $(U,V]$.

Now take $\cc=(1)$ and set
\[
 A=X^{1/2}\exp(-L^{3\nu}),\quad D_H=X/(H_0 A),\qquad
 Y_H=\frac{X}{H_0\varphi(\mm)L^2}.
\]
At the dyadic places write $u_v^*=a_v+ib_v$, $v_v^*=a_v-ib_v$,
and let $\aaa_2$ be the dyadic ideal part of $u_v^*$. Choose balanced
$u$ of size $\asymp A^{1/d}$ sufficiently close to $u_v^*$ at these
places with $(u)=\aaa_2\rr$ for an odd prime $\rr\nmid(n)$.
There are $\asymp A/L$ choices by Mitsui's theorem on the fixed
fractional ideal $\aaa_2$ with fixed local conditions, and boundedly
many per $\rr$. Enlarge the fixed dyadic modulus if necessary so
$t/u$ is close enough to $v_v^*$ to give integral unit coordinates.

We impose the congruences
\[
 p\equiv n\bmod H\rr,\qquad p\equiv n-ht_0\bmod\mm .
\]
For any fixed $D$ the norm of the modulus is at most
$A\exp(O(L^{2\nu}))<X^{1/2}L^{-D}$. Its largest prime factor determines $\rr$, and $H$
is then determined. Lemma~\ref{BV} gives a main term
$\asymp X/(LH_0\varphi(\mm) A)$ per $u$ with summable errors.
Putting $v=(n-p)/(hu)$ gives $\gg\sum_HY_H$ triples $(H,u,v)$
with $v\in\OO$, $|v_\sigma|\asymp D_H^{1/d}$ and $w=(u,v)\in\cR$.
All rotated coordinates have height $\le T\exp(O(L^{3\nu}))$.
No restriction on the small odd factors of $v$ has been used.

\section{The second moment for the sifted rotations}\label{variance}
The selected points of Section~\ref{shift} form a thin subset of a box.
We shall bound the exceptional set for the rotation average on a larger
sifted set whose size is comparable with the number of selected points.

Choose $H$ with probability $1/(H_0W_{\cH})$ and two independent uniform
rotations in $\Gamma_H$ conditioned to be different. Denote expectation
by $\E^*$. Put
\[
 \gamma\bar\gamma'=r+Is,\quad D=rs\ne0,\quad
 F_D=\prod_{\substack{\pp\mid D\\\pp\nmid\mm}}(1+20/q),\quad
 b_D=\one_{\el\mid D}
\]
with $b_D=0$ in the absence of an exceptional character. We claim
\begin{equation}\label{coinc}
 \E^*(F_D-1+b_D)=o(1).
\end{equation}
At $\pp\nmid 2H$ a zero line from each rotation coincides precisely when
$\pp\mid D$. Order the factors randomly and fix the two strings of
choices and all primes but one at which the choices differ. The last
prime has reciprocal weights of total mass $\asymp\log L$.
Consider a dyadic interval $(R,2R]$ for its norm.

In the field case the common scalar unit does not affect coincidence.
The remaining product is a fixed factor times $\pi_\pp^2$ or its
conjugate, times one of boundedly many relative unit corrections.
Indeed the logarithms of the balanced prime in the relative directions
remain bounded, so the correcting lattice vectors lie in translates of
bounded sets. Modulo a prime away from $2H$ the vanishing of either
coordinate of this product restricts $\pi_\pp=x+Iy$ to at most four
projective directions. The two equations are nonzero quadratic forms
of the shape $a(x^2-y^2)-2bxy$ and $b(x^2-y^2)+2axy$.
In the split case the component ratio is a fixed factor times
$\rho_\pp^{\pm1}$, and coincidence prescribes one of at most four
residues for $\rho_\pp$.

Put $R_0'=L^{10d}$. For odd squarefree $\ad$ with prime norms at most
$R_0'$ and $\N\ad\le\exp((\log L)^3)$ we obtain
\begin{equation}\label{coinbd}
 \Pr{}^*(\ad\mid(D))\ll C_K^{\omega(\ad)}/\N\ad .
\end{equation}
Indeed $\ad$ is coprime to $H$. The number of admissible classes is
$\ll C^{\omega(\ad)}\N\ad$ modulo $\ad\OO_E$ in the field case and
$\ll C^{\omega(\ad)}$ modulo $\ad$ in the split case. In the relevant
field $F=E$ or $K$ and modulus $\bb$, each reduced class contains
$\ll R/(\varphi_F(\bb)\log R)$ balanced prime elements in the box.
This follows by the upper bound sieve on a box of volume $O(R)$ at
level $R^{1/(10[F:\Q])}$ with sifting limit a small fixed power of the
level. Formula \eqref{lat} gives a power saving since $\N_F\bb=R^{o(1)}$,
and Mertens' theorem gives the stated factor. Use
$\varphi_E(\ad\OO_E)\ge(\N\ad)^2\prod_{\qq\mid\ad}(1-1/\N\qq)^2$
in the field case. Multiplying by $1/R$ and summing $1/\log R$ over
the intervals costs $O(\log L)$, absorbed by the conditional mass.
Only one generator per underlying prime was chosen.

The factors of norm exceeding $R_0'$ contribute $1+o(1)$ because
$\log\N D\ll L^{2\nu}$. Expand the remaining product. Terms beyond
$\exp((\log L)^3)$ have sum
$\ll\exp(-(\log L)^2/2)(\log L)^{O_K(1)}$ by Rankin's trick with
exponent $1/(2\log L)$. By \eqref{coinbd} the remaining nonconstant
terms have mean $\ll\prod_{\pp\nmid\mm}(1+C_K/q^2)-1=o(1)$.
This also bounds $\E^* b_D$ by $o(1)$ when $\N\el\le R_0'$.
Otherwise its residue characteristic $l$ exceeds $L^{10}$. Ignoring
primality, the nonzero polynomial conditions in integral basis
coordinates modulo $l$ occupy a proportion
$\ll_K l^{-1}+R^{-1/[F:\Q]}$ of the full box by the elementary root
bound. The coordinate maps onto the residue algebra are surjective.
Summing over $O(L^\nu)$ intervals still gives $o(1)$, proving \eqref{coinc}.

Choose a small fixed $\xi>0$, with $\xi<\delta$ in the field case,
and put $y_0=X^\xi$. Write $t=Q(w)$ and $P(w)=n-ht$.
Let $\cB_H$ consist of the points in a fixed multiple of the corresponding
box of Section~\ref{shift} satisfying $t\equiv t_0\bmod\mm$ and the
dyadic conditions on $w$. In the field case use sides
$\asymp(X/H_0)^{1/(2d)}$, impose $\cc\mid(t)$, and require
$tP(w)\not\equiv0\bmod\pp$ for $q<y_0$, $\pp\nmid\mm\cc$.
In the split case use the two sides $\asymp A^{1/d},D_H^{1/d}$
and require $uP(w)\not\equiv0\bmod\pp$ for $q<y_0$, $\pp\nmid\mm$.
All selected points belong to this set.

Let $X_H$ be the lattice volume of the box times these local densities.
In the field case with $\lambda_\pp=\chi_q(-1)$ the density outside
$\mm\cc$ for $q<y_0$ is
\[
 (1-\lambda_\pp/q)(1-1/q)
       \big(1-\one_{\pp\nmid H(n)}/(q-1)\big).
\]
At odd factors of $\mm$ it is $(1-\lambda_\pp/q)/q$, and at factors of
$\cc$ it is $(2q-1)/q^2$. The dyadic densities are bounded below.
The product of $1-\lambda_\pp/q$ over odd primes up to $y_0$ is
$\asymp1$ by the fixed quadratic prime ideal theorem. Thus
$X_H\asymp X V_-(y_0)V_+(y_0)/(\varphi(\mathfrak Q)\log y_0)$.
In the split case the sieving density is
$(1-1/q)(1-\one_{\pp\nmid H}/q)$ and at odd factors of $\mm$ it is
$(1-1/q)/q$. Hence $X_H\asymp X/(H_0\varphi(\mm)(\log y_0)^2)$.
In both cases, by \eqref{half} in the first case,
\begin{equation}\label{compare}
 X_H=X^{1-o(1)},\qquad X_H\ll_K \xi^{-2}Y_H .
\end{equation}

Let $Z_\gamma$ indicate that both rotated coordinates avoid $\cW$ and
both principal ideals have character $-1$ when applicable. Put
\[
 Z_H=G^{-1}\sum_{\gamma\in\Gamma_H}Z_\gamma,\quad
 \rho=\prod_{\substack{\pp\in\cW\\\pp\nmid\mm}}(1-1/q)^2\ge P_0^2,
 \qquad \lambda=\begin{cases}1&\ff=(1),\\1/4&\ff\ne(1).\end{cases}
\]
For a set $\mathcal I$ of $j\le2$ different rotations write $b(\mathcal I)$
for the product of the additional conditional densities of avoiding
$\cW$, ignoring signs. Then
\begin{equation}\label{bdens}
 b(\{\gamma\})=(1+o(1))\rho,\quad
 b(\{\gamma,\gamma'\})\le(1+o(1))\rho^2F_D,\quad
 b(\mathcal I)\gg\rho^j .
\end{equation}
There is no loss at $\mm$. At each factor of $\cc$ only the origin is excluded.
At each prime of $H$ the image and kernel are isotropic lines, so $Q(w)$ a unit
suffices in the field case. In the split case the additional exclusion
of $v=0$ costs $O(1/q)$ locally. These losses sum to $o(1)$.
Elsewhere each distinct zero line removes $q+O(1)$ admissible points,
since $Q$ restricts to a nonzero multiple of a square there and in the
split case $u$ does not vanish identically on it. Thus each costs
$1/q+O(q^{-2})$ in probability. Use $\sum_{\pp\nmid\mm}q^{-2}=o(1)$
and $(1-1/q)^{-4}\le1+20/q$ for the remaining large primes.

For the exceptional character partition the box by the real signs of
the forms and condition on the allowed classes modulo
$\operatorname{lcm}(\mm\cc,\ff)$ away from $\el$. At $\el$ the $2j$
lines are distinct if $j\le1$ or $b_D=0$. Each prescribed sign pattern
then has proportion $2^{-2j}+O((\N\el)^{-1/2})$. Indeed the local
conditions omit only $O(q)$ points of the plane. Expand the products
of quadratic character indicators and sum on parallel lines in a
direction on which no form vanishes. Away from the line through the
origin each nonempty product has distinct roots and degree at most four.
Apply the Weil bound and estimate the omitted line trivially.

For the other primes sieve simultaneously for the box conditions and
the rotated forms. As $z^d<y_0$, the excluded fraction is $\le8/q$.
Use level $X^{c_0}$, $0<c_0<1/(20d)$ and $\xi$ sufficiently small.
The two-variable version of \eqref{lat} gives a power saving on summing
the remainders, including the prescribed modulus $X^{o(1)}$.
The fundamental lemma and \eqref{compare}--\eqref{bdens} give
\[
 \sum_{w\in\cB_H}\prod_{\gamma\in\mathcal I}Z_\gamma(w)
 =X_H b(\mathcal I)\lambda^j\{1+O(e^{-c/\xi})+o(1)\}.
\]
For $j=2$ and $b_D=1$ use the upper bound with $\lambda^j$ omitted.
The constants in the exponential error are independent of $\xi$.

Put $A_H=G^{-2}\sum_{\gamma\ne\gamma'}(F_D-1+b_D)$.
Expanding the variance with the preceding three moment estimates gives
\[
 \sum_{w\in\cB_H}(Z_H(w)-\lambda\rho)^2
 \ll X_H(\lambda\rho)^2(e^{-c/\xi}+A_H+o(1)).
\]
Here the diagonal costs $O(X_H\rho/G)$, $G\rho\to\infty$, and
$F_Db_D\le F_D-1+b_D$. By \eqref{coinc},
$\sum_H A_H/H_0=o(W_{\cH})$. Thus by Chebyshev's inequality and
\eqref{compare} the number of points over all $H$ with
$Z_H<\lambda\rho/2$ is
$\ll(\xi^{-2}e^{-c/\xi}+o(1))\sum_HY_H$.
Choose $\xi$ small and then $X$ large. A positive proportion of the
selected points remains, with $T_H(\sieve;w)\gg\rho P_0^{-2}\gg1$.

Apply Lemma~\ref{transfer} on the full boxes with $J=(1)$ and $g=G$.
The number lost in passing to $T_H(\tht;w)\gg1$ is
$\ll X W_{\cH}(L^4/G+L^{-D})=o(\sum_HY_H)$ for sufficiently large
$A_0,D$, since $C_4$ is independent of $A_0$. Each surviving point
gives $\gg G/L^2$ ordered prime pairs, distinct because $Q(w)\ne0$.

In the field case the primes $p$ were distinct by construction.
In the split case $H$ and $(u)$ both divide $(n-p)$, there are boundedly
many balanced generators per $(u)$ and $v$ is determined. Hence the
multiplicity is $\ll\tau((n-p))^2$. By \eqref{mass}, \eqref{div} and
Cauchy's inequality we still have $\gg X L^{-C}$ distinct $p$.
Only boundedly many in the window generate the same ideal.

All square variables have height $T X^{o(1)}$. Each nonzero ideal
has $O(L^d)$ generators there. Pairs with a norm $\le X^\alpha$
determine at most $X^{1/2+\alpha+o(1)}$ values of $p$, and pairs of
associates at most $X^{1/2+o(1)}$. Discard these $p$. Their own norms
are $\asymp X$, larger than those of the square variables. Each
unordered ideal pair accounts for $O(L^{2d})$ ordered element pairs.
Taking $A_0\log2>B+2d+3$ in addition to the earlier lower bounds proves
the multiplicity assertion. The heights follow from the two constructions
of Section~\ref{shift}, since $3\nu<\eps$. Undoing the unit scaling
completes the proof.

\section*{Acknowledgements}

This work is supported by the National Natural Science Foundation of China
(Grant Nos.\ 12571002, 12501007 and 12526407), Young Elite Scientists
Sponsorship Program by Henan Association for Science and Technology
(Grant No.\ 2026HYTP001), High-level Talent Research Start-up Project
Funding of Henan Academy of Sciences (Grant Nos.\ 241819033, 252019083 and
242019104) and High-level Achievement Award and Cultivation Project Funding
of Henan Academy of Sciences (Grant Nos.\ 20262319007, 20262319001 and
20262319003).
\section*{Declarations}

\smallskip
\noindent\textbf{Use of generative AI.} OpenAI's ChatGPT was used to
review the arguments in the original draft, develop parts of the exposition.

\bigskip
\noindent
\begin{minipage}{\textwidth}
\small
\textbf{Tianze Wang}\quad
{\texttt{wtz@ncwu.edu.cn}}\par
Institute of Mathematics, Henan Academy of Sciences,\\
Zhengzhou, Henan 450046, P.~R.~China\\
School of Mathematics and Statistics, North China University of Water Resources and Electric Power,\\
 Zhengzhou 450046, Henan, P. R. China

\textbf{Xiaodong Zhao}\quad
{\texttt{zhaoxiaodong@hnas.ac.cn}}\par
Institute of Mathematics, Henan Academy of Sciences,\\
Zhengzhou, Henan 450046, P.~R.~China
\end{minipage}

\begin{thebibliography}{99}
\raggedright
\bibitem{BB} V. Blomer and F. Brumley,
On the Ramanujan conjecture over number fields,
\emph{Ann. of Math.} (2) \textbf{174} (2011), no.~1, 581--605.

\bibitem{BGLM} V. Blomer, L. Grimmelt, J. Li and S. L. Rydin Myerson,
Additive problems with almost prime squares, \emph{Geom. Funct. Anal.}
\textbf{33} (2023), no.~5, 1173--1242.

\bibitem{Ding} Y. Ding, H. Li, Z. Liu, Y.-C. Sun and L. Zhao,
Two additive problems with prime squares, Hexagon preprint
\texttt{2612.01415v1} (2026).

\bibitem{FI} J. B. Friedlander and H. Iwaniec,
Hyperbolic prime number theorem, \emph{Acta Math.} \textbf{202}
(2009), no.~1, 1--19. 

\bibitem{Iwaniec} H. Iwaniec, The half dimensional sieve,
\emph{Acta Arith.} \textbf{29} (1976), no.~1, 69--95.

\bibitem{IK} H. Iwaniec and E. Kowalski, \emph{Analytic Number Theory},
Amer. Math. Soc. Colloq. Publ., vol.~53, Amer. Math. Soc.,
Providence, RI, 2004. 

\bibitem{JL} H. Jacquet and R. P. Langlands,
\emph{Automorphic Forms on $\mathrm{GL}(2)$}, Lecture Notes in Math.,
vol.~114, Springer, Berlin, 1970. 

\bibitem{Kai} W. Kai, Linear patterns of prime elements in number fields, \arx{2306.16983v5}~(2026).

\bibitem{Mitsui} W. Kai, Notes on Mitsui's prime number theorem with
Siegel zeros, \arx{2209.11816v3} (2026).

\bibitem{MV} P. Michel and A. Venkatesh,
The subconvexity problem for $\mathrm{GL}_2$,
\emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{111} (2010),
171--271. 
\end{thebibliography}
\end{document}